\documentclass[11pt]{article}
\pdfmapfile{+lm.map}
\pdfmapfile{+symbols.map}
\pdfmapfile{+cm.map}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Sel}{\operatorname{Sel}}

\newcommand{\e}{\mathrm e}
\newcommand{\F}{\mathbf F}
\newcommand{\Q}{\mathbf Q}
\title{A fixed-ratio distribution for \(3\)-isogeny Selmer groups on an explicit positive-density subfamily}
\author{Requirebuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove the Weiss--Zou random-matrix law on an explicit subfamily of the rational \(3\)-torsion family. In each fixed global Selmer-ratio stratum, its relative density is \(0.6709331082\ldots\). The subfamily is the union of two complementary size restrictions on products of prime factors. A two-sided marked counting argument computes the density, while a cubic-character estimate gives the requisite equidistribution after small rows and columns have been eliminated.
\end{abstract}
\section{Statement}
Put \(H=X^{1/3}\). We sample integer pairs \(|A|\le H,\ 1\le B\le X\) with \(D=A^3-27B\ne0\), normalized by \(p\mid A\Rightarrow p^3\nmid B\). Let \(E:y^2+Axy+By=x^3\) and let \(\phi\) have kernel generated by \((0,0)\). Write
\[
 s=\dim_{\F_3}\Sel_\phi(E),\qquad h=\dim_{\F_3}\Sel_{\widehat\phi}(E')-1,\qquad j=s-h .
\]
The ratio on the stratum \(j\) is \(3^{j-2}\). Write \(P=P^+(B)\) (equal to \(1\) at \(B=1\)) and \(R=\prod_{q\mid D,\ q\equiv1\bmod3}q\).
\begin{theorem}
For every fixed integer \(j\), the set \(\mathcal G_X=\{B/P\le H\}\cup\{R\le H\}\) has relative density
\[
 \mu=1-(1-b)(1-d),\quad
 b=\theta\int_0^{1/3}\frac{u^{\theta-1}}{1-u}\,du,\quad
 d=I_{1/3}(\theta,1/2),\quad\theta=1/\sqrt2
\]
in the normalized stratum \(s-h=j\). Here \(I_x\) is the regularized incomplete beta integral. Conditional on this stratum and \(\mathcal G_X\), the distribution of \(e=\min(s,h)\) converges in total variation to
\[
 p_j(r)=3^{-r(r+|j|)}
 \frac{C_\infty}{C_r C_{r+|j|}},\quad
 C_\ell=\prod_{i=1}^{\ell}(1-3^{-i}),\qquad r\ge0.
\]
Thus \(h=e+\max(0,-j)\) has the corresponding law of Weiss--Zou. No assertion about convergence of moments or equality of the law on the full stratum is made.
\end{theorem}

\section{Local description}
Put \(r_3=\ord_3 c_3(\phi)\), and let \(\omega_1(D)\) count distinct split primes in \(\Q(\zeta_3)\) dividing \(D\), with \(\omega_{\ne3}(B)\) denoting the number of distinct primes other than \(3\) dividing \(B\). Cassels' ratio formula gives
\begin{equation} j=1+r_3+\omega_1(D)-\omega_{\ne3}(B).\label{ratio}\end{equation}
Indeed, the real factor is \(1/3\) and the local exponent at \(p\ne3\) is \(\mathbf1_{p\mid D,\ p\equiv1\bmod3}-\mathbf1_{p\mid B}\). At a prime dividing just one of \(B,D\), the minimal discriminants \(B^3D,BD^3\) and split multiplicative reduction give the exponent using \cite[Lemma 2.7]{bklos}. The \(B\)-only reduction is split; the \(D\)-only reduction splits just for \(p\equiv1\bmod3\) (at \(2\) its tangent cone is \(v^2+uv+u^2\)). At a common prime the valuations of \(B,D\) agree and are \(1\) or \(2\), and the reduction is additive. The formal and nonsingular groups are \(3\)-divisible and the component group has order at most \(4\). The dual local image is therefore at most a line, and is exactly the line of \([B]\), whose valuation is nonzero modulo \(3\). The descent function \(y\), with divisor \(3[P_0]-3[O]\) for \(P_0=(0,0)\), gives this class up to inversion at \(-P_0\); the normalization at infinity is a cube.

For clarity the \(3\)-local image is computed here. Set \(u=\ord_3 A,\ v=\ord_3 B\) and let \(L_3\) denote the dual image in \(\Q_3^\times/\Q_3^{\times3}\), with valuation and unit coordinates; \(r_3=1-\dim L_3\). If \(u=v=0\), the original kernel is étale over the good model and its Kummer image is unramified by \cite[Proposition 2.7(d)]{ces}; thus \(L_3\) is the unit line. If \(u=0<v\), the two curves have split multiplicative reduction with respective minimal discriminant valuations \(3v,v\). The normalized isogeny has unit differential multiplier, so \(c_3=1/3\) and \(L_3\) is full.

Suppose \(u\ge1\). Classes of points with \(\ord_3 x<0\) are trivial, since for \(z=-x/y\), \(-z^3y=1-Az-Bz/x\equiv1\bmod9\). If \(v=1,2\), \([B]\) supplies a nonzero valuation. For unit \(x\), the equation modulo \(9\) shows that a noncube unit value is possible exactly when \(A+B\not\equiv0\bmod9\). In detail \(x\equiv1\bmod3\), hence \(x^3\equiv1\bmod9\), and \(Ax+B\equiv A+B\bmod9\); for \(x=1\) the two roots modulo \(3\) lift by Hensel. For \(k=\ord_3 x>0\), putting \(l=\ord_3 y,\ l'=\ord_3(y+Ax+B)\) gives \(l+l'=3k\). Translation by \(P_0\) and \(-P_0\) gives \(x\)-valuations \(v+l-2k\) and \(v+l'-2k\), in either order. One is nonpositive: for \(v=1\) use \(\min(l,l')\le\lfloor 3k/2\rfloor\); for \(v=2\), \(k=1\) is impossible modulo \(9\), and for \(k\ge2\) the minimum equals \(2\). The translations change the class only by \([B]\). The points with \(x=0\) supply only that line. If \(v=0\), all classes are units by the valuation of the same equation, and \(L_3\) is the full unit line if \(B\) is a noncube. Otherwise scale to \(B=1\). At \(3\mid x\) the unit factor is a cube modulo \(9\), and at \(3\nmid x\), write \(x=-1+3k,\ y=1+3l\). A solution requires \(A=3+9c\), and then \(l^2=c\bmod3\). A noncube arises precisely for \(c=1\bmod3\); take \(k=0\) and lift the divided equation by Hensel. These cases determine the local type modulo \(27\); the proportions of \(r_3=-1,0,1\) in the full \(3\)-adic box (including the normalization restriction) are \(70/243,\ 154/243,\ 16/243\).

The dual Selmer group is thus the kernel of a cubic-residue matrix on the prime coordinates of \(3B\); the row for \(q\equiv1\bmod3\) dividing \(D\) is the appropriate cubic unit character, with the common-prime diagonal chosen to vanish on \([B]\). The pure valuation conditions at primes outside \(3B\) have already been imposed. At \(3\), impose the annihilator of \(L_3\) in the two local coordinates. A pure valuation pivot removes its row and the \(3\) column, leaving at most one \(3\) row whose unit coefficient is nonzero. Delete a nonzero \([B]\) column: the kernel loses one dimension, while the rank is unchanged. Outside a negligible set the column deleted below is \(P\) with \(\ord_P B=1\), and the reduced matrix has right nullity \(h\) and row-minus-column count \(j\) by \eqref{ratio}. This is the matrix in \cite[Sections 2--3]{wz} in the good-\(3\) case.

\section{Marked fixed-ratio counting}
Write \(L=\log\log X\), \(U=(\log X)^{\sqrt2-3/2}/\sqrt L\). The mass of a fixed ratio stratum is \(\asymp_j HXU\). We give the marked version needed below. For fixed positive \(\delta\), mark ordered, distinct prime divisors on each side with positions \(x_i=\log_X p_i,\ y_i=\log_X q_i\), all at least \(\delta\), each side's sum at most \(1-\delta\). Give the \(D\)-side marks their split or inert color. Their joint factorial measures conditional on the stratum tend on interior boxes to
\begin{equation}
 \theta^k(1-\textstyle\sum x_i)^{\theta-1}\prod_i\frac{dx_i}{x_i}
 \ (1-\textstyle\sum y_i)^{\theta-1/2}
 \prod_i\theta_{\epsilon_i}\frac{dy_i}{y_i},\qquad
 \theta_{\rm split}=\theta,\quad\theta_{\rm inert}=1/2.
 \label{marks}
\end{equation}

Here are the analytic details for the count and the uniformity with marks. Initially impose normalization at a fixed finite set of primes, and fix a residue pair for \(A,B\) modulo a fixed modulus \(M\) that encodes these conditions and the type at \(3\). Weight the two sides by \(u^{\omega_{\ne3}(B)},v^{\omega_1(D)}\), and use the circle integral for \(A^3=27B+D\). Work with \(u,v\) on compact subsets of \(\mathbb C\). The weighted \(B,D\) sums have squared \(L^2\)-norms \(O(X(\log X)^C)\); on a side restricted to length \(X/(\log X)^J\) the same estimate has the additional factor \((\log X)^{-J}\). This follows from the usual divisor-function majorant for bounded powers of \(\omega\). The number of admissible marks for one integer is bounded in terms of \(\delta,k,l\), so these estimates persist with marks. Thus we may discard the range in which either \(|D|\) or \(B\) is smaller than \(X/(\log X)^J\), taking \(J\) sufficiently large. Outside the arcs \(q\le T=(\log X)^{B_0},\,|\alpha-a/q|\le T/X\), the \(A\) sum is \(O(H T^{-1/5}+HX^{-c})\). To obtain this, approximate with denominator \(\le X^{49/50}\), apply the cubic Weyl inequality when \(q>X^{1/50}\), and otherwise split into the \([M,q]\) residue classes. The latter costs \(O_M(q(1+X|\alpha-a/q|))\); the normalized complete sum is \(O_M(q^{-1/5})\) by the complete cubic Weyl bound, and the normalized real integral is \(O((1+X|\alpha-a/q|)^{-1/3})\). Cauchy and Parseval then make the removed integrals smaller than any prescribed logarithmic scale.

For each integer sum on a principal arc, average its additive numerator over the units modulo \([M,q]\) equal to \(1\bmod M\). This changes the sum by \(O(X(\log X)^{-N})\) for arbitrary fixed \(N\). Indeed remove the largest prime \(p>\exp((\log X)/L^2)\) and apply Siegel--Walfisz in classes of modulus \([M,q]\) to that prime. If it is marked, the mark conditions give intervals after its cofactor is fixed. If not, they are fixed conditions on that cofactor. The same holds for order constraints and split or inert colors. Partial summation costs a fixed power of \(\log X\). Integers with all primes below the cutoff cost \(X\exp(-L^2+O(L))\) by the Rankin bound at \(1-L^2/\log X\); a squared prime above the cutoff costs a negative power of \(\log X\) of arbitrary order by Cauchy. These estimates justify averaging before removing the marked products.

For \(p^a\parallel q,\ p\nmid M\) the resulting local multiplier on an integer of valuation \(l\) is \(0,-1/(p-1),1\) according as \(l<a-1,\ l=a-1,\ l\ge a\). At primes dividing \(M\), the averaging imposes \(l+\ord_p c\ge a-\ord_p M\) when \(a>\ord_p M\), where \(c\) is the integer-sum phase multiplier, and otherwise only a phase on the fixed local unit remains. After decomposing fixed-unit classes into Dirichlet characters \(\psi\bmod M\), the basic Euler factors are those of
\[
 L(s,\psi)^u,\qquad L(s,\psi)^w L(s,\psi\chi_{-3})^{w-1},
 \quad w=(1+v)/2.
\]
The corrective Dirichlet series on each side has absolute norm on \(\Re s=1-\epsilon\) bounded by \(O(q^{-1+2\epsilon})\) for any sufficiently small fixed \(\epsilon>0\). For example, at \(p\nmid M\) dividing \(q\), the exceptional valuation \(a-1\) already pays \(1/(p-1)\), and the remaining geometric sum starts at \(a\). Multiplication by the inverse basic Euler factor is harmless in this absolute norm; products of bounded local constants cost \(O_\epsilon(q^\epsilon)\), adjusting \(\epsilon\) at the preceding step. The factors not dividing \(Mq\) agree to first order. The \(M\)-part is fixed and satisfies the same bound up to a constant. Partial sums of the basic products admit fixed-modulus Selberg--Delange expansions of any fixed order \cite[Chapter II.5]{tenenbaum}: the exponent is \(u\) or \(w\) for the principal character, \(w-1\) for the \(D\)-side quadratic lift, and zero with all main coefficients vanishing when there is no pole factor. The finite-modulus zero-free region supplies the analytic coefficients, with uniformity on compact \(u,v\) sets. In convolving, truncate the correction at the square root of the length, expand its logarithmic factors, and bound the tail and each log moment by the stated absolute norm, with a smaller \(\epsilon\) if needed.

For marks, strip the mark products \(m_B,m_D\) only after the unit averaging. The mark primes exceed \(X^\delta\) and so are prime to \(Mq\); on replacing an integer by its mark product times the cofactor, the Ramanujan factors do not change and the fixed-modulus unit classes are permuted. The principal term is unchanged by this permutation. The cofactor length is at least \(X^\delta/(\log X)^J\), so all logarithmic remainders remain uniform. The cost of summing the errors is bounded because \(\sum (m_Bm_D)^{-1}=O_{\delta,k,l}(1)\) by Mertens' theorem. Repeated marks due to a prime dividing its own cofactor can be reinserted with power-saving loss, from \(\sum_{p\ge X^\delta}p^{-2}\) and the bounded-power divisor majorants. The errors after restoring the real phases by partial summation can be made arbitrarily log-small by choosing sufficiently many expansion terms. The series in \(q\) is summable, bounded by a multiple of \(\sum q^{-6/5+4\epsilon}\). In the real integral, replacing \(\log(t/m)\) by \(\log X(1-\log_X m)\) costs one power of \(\log X\) relative to the principal term: \(1-\log_X m\ge\delta\), and \(|\log(t/X)|\) is integrable for each of the two real coordinates. The \(D\)-side quadratic term also costs a power of \(\log X\). Thus each mark supplies \(u/p\), \(v/q\), or \(1/q\), respectively, and each logarithmic cofactor volume supplies \((1-\log_X m)^{u-1}\) or \((1-\log_X m)^{w-1}\).

The unmarked main term is \(HX(\log X)^{u+w-2}\) times an analytic local factor, positive for positive \(u,v\). Its real factor is the volume of \([-1,1]\times[0,1]\); its finite-prime factors are the normalized local averages along \(D=A^3-27B\). For \(p\ne3\), the joint divisibility density is \(p^{-2}\), and normalization subtracts \(uv/p^4\) at split \(p\) and \(u/p^4\) at inert \(p\). Absolute convergence after dividing off the first-order Euler terms follows because the remaining factors are \(1+O(p^{-2})\) on compact sets. At fixed finite normalization this description follows by finite Fourier inversion; for \(p\nmid M\), principal terms from numerator denominators divisible by \(p^2\) vanish by the valuation multipliers, and for \(p\parallel q\) sum over primitive numerators on the \(A\) side to get zero. Impose \(j\) by setting \(u=z^{-1},v=z\) and extracting \([z^j]\) after multiplying each \(3\)-type by \(z^{1+r_3}\). On \(|z|=\sqrt2\), the modulus of the exponential term falls by \(\exp(-\sqrt2 L(1-\cos t))\). The Gaussian central part has order \(L^{-1/2}\), with the local factor evaluated at \(z=\sqrt2\). For fixed \(j\) this gives \(\asymp_j HXU\); in the marked ratio the local factor cancels. Mertens for the two prime colors now gives \eqref{marks}.

Finally remove the finite normalization cutoff. For \(p\mid A,\ p^3\mid B\), scale \(A=pA',B=p^3B'\), replacing \(X\) by \(X/p^3\); the number \(\omega_{\ne3}(B)\) and \(\omega_1(D)\) can each change by at most one. For \(p\le X^{1/6}\) the preceding unnormalized coefficient upper bound at the finitely many adjacent indices gives \(O_j(HXU/p^4)\). For larger \(p\) use \(A\ne0\) and the trivial count; \(A=0\) costs \(O(X)\). Thus removing primes \(p>K\) costs \(O_j(HXU\sum_{p>K}p^{-4})+o(HXU)\), also with marks. Take \(X\to\infty\) first and \(K\to\infty\) second. This completes the marked count.

\section{The density of the union}
On either side sample the marks without replacement with probability proportional to their logarithmic sizes. The total logarithmic sizes tend to \(1\): the lower tails \(B,|D|\le X/(\log X)^J\) are negligible, and repeated factors and the \(3\)-part have \(o(1)\) scaled total size after discarding an exceptional set of size \(o(HXU)\). For the latter discard integers with a square dividing them whose square root exceeds \(\exp(cL^2)\), with a sufficiently small absolute \(c>0\); the product of the prime powers with exponent at least two is bounded by the cube of the square root of such a square. This leaves a bound \(\exp(O(L^2))\) on the repeated-power part. Formula \eqref{marks} in size-biased order, with the substitution of each new size divided by the remainder, gives independent successive ratios \(\operatorname{Beta}(1,\theta)\) and \(\operatorname{Beta}(1,\theta+1/2)\) on the two sides. The \(D\) colors are independent, split with probability \(\theta/(\theta+1/2)\). For any fixed number of draws the limiting density has integral \(1\), so mass cannot escape to the boundary. After \(k\) draws the expected remainder is \((a/(1+a))^k\) at parameter \(a\); hence the same convergence holds for maxima and for sums of split parts.

The limit of \(\log_X P\) has upper tail at \(v>1/2\) equal to the expected number of parts \(>v\), namely \(\theta\int_v^1(1-x)^{\theta-1}\,dx/x\). The sum of split \(D\)-parts has law \(\operatorname{Beta}(\theta,1/2)\): if \(S\sim\operatorname{Beta}(1,\theta+1/2)\), \(I\) is the first color, and \(T'\) an independent copy of the sum, the recurrence is \(T=IS+(1-S)T'\). A Dirichlet vector with parameters \(1,\theta,1/2\) verifies the beta solution, and uniqueness follows from vanishing residual mass. The two limits are independent and neither has an atom at the threshold. This gives \(b,d,\mu\) as stated. Counting with an auxiliary small tilt in the number of prime factors in the saddle-point calculation also shows \(\omega_{\ne3}(B),\omega_1(D)\ge L/3\) with probability \(1-o(1)\), since both linear coefficients at the saddle are \(\theta L\).

\section{Equidistribution with one small factor}
Fix \(\eta>0\) and first use the smaller bounds \(B/P\le X^{1/3-\eta}\) or \(R\le X^{1/3-\eta}\). Let \(Z=\exp(L^5),Y=\exp(L^9)\). Call rows and columns whose indexing primes are at most \(Y\) small, also including any \(3\)-coordinate. We show that entries between nonsmall rows and columns can be replaced by independent uniform elements of \(\F_3\), in the sense of an \(o(HXU)\) error in any bounded test on the matrix and its dimensions. Extra one-sided conditions on the integers are permitted; this covers the intersection of the two size restrictions.

Discard pairs with more than \(CL\) prime factors on either side for sufficiently large \(C\), repeated-power part exceeding \(\exp(O(L^2))\), \(P\le Y\), or a common prime \(>Y\). The costs are \(o(HXU)\) from bounded-power divisor estimates, the square divisor bound above, \(B\le Y^{CL}\exp(O(L^2))=X^{o(1)}\) when \(P\le Y\), and \(O(HX\sum_{p>Y}p^{-2})+O(X)\) for common primes. In both cases write \(A^3=uc r+v n\), with
\[
 (c,r,n;u,v)=(B/P,P,D;27,1)\quad\hbox{or}\quad(R,D/R,B;1,27).
\]
Expand the tests in Fourier series on matrix entries, retaining terms with a nonzero frequency between nonsmall primes. There are \(\exp(O_C(L^2))\) choices for the local types, positions, and frequencies, with coefficients of absolute value at most \(1\). For fixed \(c\), the weights separate on \(r,n\). In the first case a character in \(r=P\) at a prime dividing \(n=D\) can be included in the \(n\)-weight only when it occurs through a fixed residue class of \(P\) at a small common prime already dividing \(c\). Otherwise the entire \(P\)-column has been deleted. The first case may discard \(B\le X^{1-\eta/2}\), at power-saving cost, so \(P>H\) and hence does not divide \(D\).

Let \(S(\alpha),F_c(t),G_c(\alpha)\) be the sums on \(A^3,-ur,-vn\), smoothing the endpoints of \(A/H\) on scale \(1/Z\) and fixing \(A\bmod27\). The \(c\)-term of the circle integral is
\[
 \int_0^1 F_c(t)\frac1c\sum_{\nu\bmod c}
       S((t+\nu)/c)G_c((t+\nu)/c)\,dt .
\]
Use the arcs \(Q\le Z,\ |t-a/Q|\le 2Zc/(QX)\). To bound the complement, write \(V=H/c,\ N=VH\). The \(\nu\)-average of \(|S|^2\) groups by \(A^3\bmod c\); a cube fiber has at most \(\exp(O_C(L^2))\) members among residues (at each simple prime it has at most three, and the repeated-power part is bounded by the cutoffs). Cauchy within each fiber reduces the bound to pairs \(A'=A+ck\), with diagonal \(O(H)\). For \(k\ne0\) the resulting quadratic sum satisfies
\[
 |T_k|^2\ll H+\sum_{\ell\ll H}\min(H,\|6\cdot27^2 k\ell t\|^{-1}).
\]
On the complement Dirichlet approximation gives \(Z<Q\le NH/Z\) and \(|t-a/Q|\le Q^{-2}\), absorbing integer rounding in the arc width. Group products \(k\ell\), apply divisor-square Cauchy and the spacing bound in blocks of length \(\asymp Q\). The fixed integer \(6\cdot27^2\) changes only constants and block lengths. With \(\sum_{m\le O(N)}d(m)^2\ll N(\log X)^3\), the double sum is bounded by
\[
 O\big((N(\log X)^3 H(N/Q+1)(H+Q\log X))^{1/2}\big)
 \ll NH Z^{-1/2}(\log X)^2 .
\]
Cauchy in \(k\) gives a uniform bound \(\exp(O_C(L^2))H^2c^{-1}Z^{-1/4}\log X\) for the \(S\)-average. With \(\|F_c\|_2^2\ll X/c,\ \|G_c\|_2^2\ll X\), the complementary integral summed over \(c\) is \(o(HXU)\) even after all Fourier terms, since only a harmonic sum in \(c\) is lost.

On a principal arc let \(t=a/Q+c\beta\). Poisson in \(A\) modulo \([27,cQ]\) leaves only the real zero frequency, with arbitrary power saving in \(X\) for the others since \(Z[27,cQ]/H\ll X^{-\eta}Z^2\). The resulting local factor at fixed \(n\), before the Jacobian \(c\), is
\[
 [27,cQ]^{-1}\sum_{\substack{x\bmod[27,cQ]\\x\equiv A_0\bmod27\\x^3\equiv vn\bmod c}}
             \e\big(a(x^3-vn)/(cQ)\big),
 \quad \e(t)=e^{2\pi i t}.
\]
Write \(c=c_0c_1\) with \(c_1\) the product of primes \(>Y\). They are simple, prime to \(27c_0Q\) and to \(n\). Reindex \(a'=a\bar c_1\bmod Q\). Including the Jacobian, the factor is \(K_{c_0}(a',Q;n)\) times
\[
             \prod_{\substack{\ell\mid c_1\\ \ell\equiv1\bmod3}}
             (1+\chi_\ell(vn)+\overline{\chi_\ell(vn)}) .
\]
The small coefficient is bounded by \(\exp(O_C(L^2))\), by the cube-fiber estimate. The real phase in \(n\) is \(\e(-vn\beta)\); the \(r\)-sum remains bounded by \(O(X/c)\) and the factor from \(A\) by \(O(H)\).

We record the saving for the surviving two-prime terms. For distinct primes \(p\asymp M,q\asymp N\) (with \(q\) split), \(i\not\equiv0\bmod3\), and bounded coefficients,
\begin{equation}
 \left|\sum_{p\ne q}\alpha_p\beta_q\chi_q(p)^i\chi_p(q)^k\right|
       \ll MN\min(M,N)^{-1/16} . \label{bili}
\end{equation}
The second factor is absent at inert \(p\). Cubic reciprocity over \(\Q(\zeta_3)\) writes the summand as a nonprincipal residue character in a primary generator of the longer-side prime, modulo the shorter-side prime ideal factors. At a split shorter prime its two exponents are \(i+k,i-k\) up to simultaneously permuting or changing signs; they cannot both vanish. When the longer prime is inert, use a nonprincipal character in the rational integer instead. Write \(S_0,T_0\) for the short and long lengths. Raise the long-side sum to the eighth power. By unique factorization its coefficients, grouped by products, have squared norm \(O(T_0^8)\). Extend by zero to the disk of norms \(O(T_0^8)\) (or the interval in the rational case). The Gram matrix of the short-side characters on that disk has diagonal \(O(T_0^8)\) and off-diagonal \(O(dT_0^4+d^2)\) where \(d\ll S_0^2\) is an integer modulus for both rows. The off-diagonal bound uses exact cancellation on complete residue cells; the analogous interval remainder is \(O(d)\). There are \(O(S_0)\) rows, and \(S_0\le T_0\), so the largest absolute row sum is \(O(T_0^8)\). Therefore the sum of sixteenth powers is \(O(T_0^{16})\); H\"older proves \eqref{bili}. Zero extension at the selected prime obviates the diagonal \(p=q\).

For \(c=B/P\), expand the root factors. A nonzero observed entry retains \(\chi_q(p)^i\) with \(i\ne0\), and the root factor only supplies a possible reciprocal-direction character. For \(c=R\), whenever the root exponent at the chosen \(q\) is nonzero, move the selected column to \(P\) on the \(B\)-side: that column had no Fourier frequency before this root expansion, and \(\ord_P B=1\). Thus the combined exponent there cannot cancel. Otherwise keep the original position. After the other prime factors are fixed, the two selected primes are on different sides and all extra restrictions on them separate. The coefficient \(K_{c_0}\) depends only on the small part \(c_0\) and the other side, so abs values in the \(n\)-sum can be realized by phases depending only on \(c\) before applying \eqref{bili}. For \(c\asymp T\) and selected prime lengths \(M_1,N_1\), there are \(O((T/M_1)(X/N_1))\) choices of the cofactors. The bound on the sum over \(c\) of the \(n\)-sum in absolute value is \(TX\exp(O_C(L^2))Y^{-1/16}\); dyadic partitions cost only a power of \(\log X\). Multiplying \(O(X/T)\) for \(F_c\), \(O(H)\) for the real \(A\)-integral, and \(O(Z^3/X)\) for the \(\beta\)-widths of the arcs gives \(o(HXU)\). Here \(Y^{-1/16}\) dominates every other indicated cost. Fourier terms with only zero frequencies between nonsmall primes are precisely those retained by the independent uniform replacement. This proves the claimed equidistribution.

\section{Small rows, small columns, and the limiting law}
With \(z_0=\exp((\log X)^{3/4})\), outside \(o(HXU)\) pairs the small columns are independent on rows with \(Y<q\le z_0\), and the small rows independent on columns with \(Y<p\le z_0\). To see this, a nonzero small column combination gives a noncube \(b\) supported on small primes; each split \(q\) in that range for which \(b\) is not a cube must avoid \(D\). A small row combination gives a nonprincipal cubic character (possibly with a \(9\)-part); each \(p\) in the range where it is nontrivial must avoid \(B\). The \(3\)-row nonzero unit coefficient ensures nonprincipality; the \(3\)-column gives a noncube even over \(\Q(\zeta_3)\). We may discard \(P\le z_0\) by the same \(X^{o(1)}\) bound and large common primes by the previous cutoff.

The forbidden prime reciprocal sums are at least \(L/4-O_C(\log L)\) and \(L/2-O_C(\log L)\), respectively. For the column relation use the nontrivial cubic Kummer character over \(\Q(\zeta_3)\); for the row relation use the rational cubic character. Each conductor has logarithm \(O_C(L^{10})\). At \(\sigma=1+1/\log z_0\), the nonprincipal \(L\)-function is \(O(\log(2f))\) with \(f\) the conductor norm: sum trivially to \(f\), then use the zero complete residue sums and the \(O(\sqrt{Tf}+f)\) cell-boundary count in a disk of norm radius \(T\), or the analogous one-dimensional interval estimate. Its real Euler logarithm gives an upper bound \(O_C(\log L)\) for the inverse-prime sum of the real character values. Replacing \(p^{-\sigma}\) by \(p^{-1}\) to \(z_0\), dropping the primes \(\le Y\), and dropping prime powers cost \(O_C(\log L)\); the tail above \(z_0\) costs \(O(1)\). At split primes the two values are complex conjugates; the indicator of nontrivial value is \(2(1-\Re\chi)/3\). This yields the two required sums, using Mertens' theorem.

For a relation with squarefree non-\(3\) support \(d\), the relevant side must be divisible by \(d\). Apply even-order Bonferroni through \(2\lceil10 L\rceil\) to the forbidden primes. For any forbidden-prime product \(l\), one counts a single \(B\)-residue modulo \(dl\) for each \(A\), with error \(O(1)\); the coprimality to \(27\) is built in. Summing these errors over all \(d,l\) costs \(HX^{o(1)}\), since the relation supports have at most \(CL+1\) primes \(\le Y\), and the forbidden primes are \(\le z_0\). The truncation tail is \(O(e^{-10L})\) using the elementary exponential series and the upper bound \(L+O(1)\) for the reciprocal sum. The relation-support reciprocal sum with multiplicity is \(O((\log Y)^2)\), from \(\prod_{p\le Y}(1+2/p)\). Thus the failure estimates are \(HX\exp(-L/4+O_C(\log L))+HX^{o(1)}=o(HXU)\). A factorial-moment bound using prescribed small prime divisors shows each small side has \(o(L)\) indices in probability: at \(\ell\ge\epsilon L\) the bound is \(HX(O(\log L))^\ell/\ell!+HX^{o(1)}\) on each side.

Now fix the small rows and columns, their counts \(v_0,u_0\) and the rank \(d_0\) of the common small corner. Eliminate the corner's \(d_0\) pivots. Then eliminate the remaining \(u_0-d_0\) small columns and \(v_0-d_0\) small rows using their full ranks in the two bordering strips. These operations only add fixed matrices to the nonsmall corner, apply invertible row and column maps, or take submatrices. The remaining rectangle is therefore uniform independent, both dimensions reduced by \(k_0=u_0+v_0-d_0=o(L)\), and the difference stays \(j\). Both dimensions tend to infinity in probability by the count above. A uniform \(m\)-by-\((m+|j|)\) matrix has smaller nullity \(r\) with probability
\[
 3^{-r(r+|j|)}\,\frac{C_m C_{m+|j|}}{C_r C_{r+|j|} C_{m-r}}\quad(0\le r\le m).
\]
This follows by choosing its rank-\((m-r)\) image and counting surjections onto it, and has a summable majorant independent of \(m\). It converges in total variation to \(p_j\). The pivot success condition only uses the strips, not the replaced corner. Inclusion--exclusion in the two truncated size regions transfers the uniform-matrix law to their union. Finally let \(\eta\) decrease to zero: the lost relative mass tends to zero by the continuous marginal laws in Section 4. This completes the proof.

\noindent AI tools used: ChatGPT
\end{document}